\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Sharp variation bounds for martingales near exponent two}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  How much variation can one find by choosing observation times after
seeing a martingale? For Hilbert space martingales we determine
the weighted variation constant up to absolute factors, uniformly
in the integrability exponent $s$, the variation exponent $q$,
the weight characteristic $A$ and the number of steps.
Over all horizons and for $q>2$ the answer has order
$(s' A^{1/(s-1)}+(sA)^{1/q})\sqrt{1+\log(q/(q-2))}$,
where $s'=s/(s-1)$. At two a double-logarithmic discount on small
increments gives the sharp weighted Orlicz bound. Real martingales
suffice for all lower bounds. A related estimate characterizes
martingale type $p$ by strong $p$-variation in mean $p$ for $1<p<2$.

\end{abstract}

\section{Choosing observation times after the walk}
Consider two independent fair signs. If they agree, taking both
steps together gives squared displacement four. If they differ,
keeping the steps separate gives two. The best partition chosen
afterwards thus gives three in expectation. Either partition
fixed in advance gives only two.

Throughout, the horizon $n$ is a positive integer. In the weighted
estimates we seek constants uniform over all filtered probability
spaces. Ratios are taken over inputs with
$0<\|X\|_{L^s(w)}<\infty$.

A fair sign walk of length \(n\) spends exactly \(n\) units of squared step length. At any fixed partition the expected sum of squared increments is still \(n\). If we choose the partition after seeing the path, the sum can instead be of order \(n\log\log n\). For the precise asymptotic in the independent case see \href{https://www.numdam.org/item/AIHPB_2015__51_4_1597_0/}{Lewko and Lewko}.

We ask for a bound valid without independence, bounded jumps or a regular filtration. For a path \(S_0,\ldots,S_n\) put

\[ V_q(S)=\max_{0=t_0<\cdots<t_m=n}
       \left(\sum_{j=1}^m\|S_{t_j}-S_{t_{j-1}}\|^q\right)^{1/q}.\]

Use natural logarithms. A positive integrable weight \(w\) on a filtered probability space has characteristic

\[ [w]_{A_s}=\sup_{0\le i\le n}
 \left\|\mathbb E_i w\,(\mathbb E_i w^{-1/(s-1)})^{s-1}\right\|_\infty,
 \quad 1<s<\infty ,\]

where \(\mathbb E_i\) is conditional expectation at time \(i\). Write \(L^s(w)\) for the norm with measure \(w\,d\mathbb P\).

\begin{statementblock}{Theorem}{variation}{Weighted variation}

Let \(S_i=\mathbb E_i X\) for an integrable Hilbert space valued variable \(X\). Fix \(1<s<\infty\), \(2\le q<\infty\) and \(A\ge1\). Write \(C_s(n,q,A)\) for the least constant in

\[ \|V_q(S)\|_{L^s(w)}\le C_s(n,q,A)\|X\|_{L^s(w)},\quad [w]_{A_s}\le A .\]

For \(t\ge1\) define \(B(t)=1+\min\{\log(1+\log t),\log(q/(q-2))\}\), with infinite second entry at \(q=2\). Put

\[ s'=s/(s-1),\quad x=\min(n,s'A^{1/(s-1)}),\quad y=\min(n,sA).\]

Then with absolute comparison constants,

\[ C_s(n,q,A)\asymp
 A^{1/s}\left[x^{1/s}\sqrt{B(n/x)}
       +y^{1/q-1/s}\sqrt{B(n/y)}\right].\]

In particular, for \(q>2\),

\[ \sup_n C_s(n,q,A)\asymp
 (s'A^{1/(s-1)}+(sA)^{1/q})\sqrt{1+\log(q/(q-2))}.\]

Both comparisons hold even for real martingales.

\prooflink{variation}{Proof}\end{statementblock}

The two terms count different ways to spend the available time. One example concentrates the input on paths that repeatedly grow in value. The other makes repeated excursions and returns to zero. If the weight pays for many excursions, each has fewer steps left in which to build variation. At one step both mechanisms give \(A^{1/s}\) up to constants.

\href{https://arxiv.org/pdf/1908.05937\#page=2}{Zorin-Kranich, Theorem 1.1} obtained \(\sqrt{q/(q-2)}\) with weight power \(\max\{1,1/(s-1)\}\). His Remark 1.3 gives the logarithmic obstruction from Qian\textquotesingle s example. We match that obstruction together with the weight loss. The bound uniform in the horizon passes to closed right-continuous martingales on compact intervals by increasing finite grids with dense union containing both endpoints.

\subsection{Why two crossings?}\label{why-two-crossings}

At a fixed cost scale, a path with a large displacement must first reach a quarter of a threshold. The probability of completing the trip is exponentially small. This handles the number of candidate intervals at that scale, but a jump can be charged at many scales. The first crossing records how much variance came from jumps smaller than the scale. This makes the charges summable below two. At two the horizon supplies a different cutoff.

To see both effects at once, measure the list of increments by a norm. Taking the sum keeps all intervals, the maximum keeps one, and an intermediate power gives weighted variation. A deterministic inequality will reduce the entire norm to its values on constant lists.

\subsection{Two sides of the critical exponent}

The benchmarks are the weighted estimate of
Zorin-Kranich~\cite{zk}, the independent-increment asymptotic
of Lewko and Lewko~\cite{ll}, and the smoothness criterion of
Pisier~\cite[Theorem 4.59]{pisier}. We first work at and below
two, then use the quadratic case to prove the weighted theorem.
The middle sections show what changes when the only available
cost is the sum of the observed jumps raised to a power.

The weight powers for positive sparse operators also occur in
Chen, Jiao, Quan and Wu~\cite[Lemma 6.1]{cjqw}. Our estimate
for two counts uses the mixed sparse principle of
Gon\c calves and Lorist~\cite[Theorem A]{gl}. We include its proof
in the form needed to charge the duration of each excursion.

\paragraph{The maximal estimate used below.}
For any finite positive measure $\mu$ and $h\ge0$ in $L^a(\mu)$,
$a>1$, put $M h=\max_i\mathbb E_i^\mu h$. Splitting the event
$\{M h>\lambda\}$ by its first crossing gives
$\lambda\mu(M h>\lambda)\le\int_{\{M h>\lambda\}}h\,d\mu$.
Multiply by $a\lambda^{a-2}$ and integrate to obtain
\[
 \int (M h)^a\,d\mu
 \le \frac{a}{a-1}\int h(M h)^{a-1}\,d\mu .
\]
H\"older gives Doob's inequality with constant $a/(a-1)$.
This argument works under either weighted measure and, by
restriction to events known at the starting time, conditionally.

\section{Two crossings suffice}\label{sec:1}

Fix \(1<p\le2\). A real Banach space has martingale type \(p\) with constant \(T\) if every finite martingale difference sequence \(d_i\) satisfies \(\mathbb E\|\sum d_i\|^p\le T^p\sum\mathbb E\|d_i\|^p\). Write \(S_j=\sum_{i\le j}d_i\), \(b_i=\|d_i\|\), \(c_i=b_i^p+\mathbb E_{i-1}b_i^p\) and \(C=\sum_{i=1}^n c_i\). Take a norm \(G\) on \(n\) coordinates invariant under permutations and sign changes, with \(G(e_1)=1\). Such a norm is called symmetric. It increases with the absolute coordinates by convexity. Let \(F^p\) be the maximum of \(G((\|S_j-S_i\|^p)_{(i,j]})\) over disjoint intervals of steps, padding with zeros. Shortening intervals permits diameters in place of displacements. Set

\[ H_p(t)=\left(1+\min\{\log(1+\log t),\log(2/(2-p))\}\right)^{p-1},
 \quad K=\max_{1\le j\le n}H_p(j)G(\mathbf1_j)/j ,\]

where \(\mathbf1_j\) has \(j\) ones followed by zeros and we use an infinite cutoff at two.

\begin{statementblock}{Theorem}{moments}{Observed and conditional costs}

For \(r\ge1\) and an absolute \(A\),

\[ \|F^p\|_r\le A T^p(K+\min\{r,n\}^{p-1})\|C\|_r.                 \tag{1}\]

In particular, for \(p<2\) unrestricted \(p\)-variation satisfies

\[ \mathbb E V_p^p \le A' T^p(1+\log(2/(2-p)))^{p-1}
                         \sum_i\mathbb E b_i^p .                 \tag{2}\]

\prooflink{moments}{Proof}\end{statementblock}

Conversely the full interval in (2) gives martingale type \(p\). The scalar comparison below two appears in \href{https://webusers.imj-prg.fr/~gilles.pisier/ihp-pisier.pdf}{Pisier, Theorem 6.2}. Theorem 4.59 of the same notes assumes uniform smoothness of power \(p_1>p\) in an equivalent norm. Here the variation exponent can equal the martingale type exponent below two. The converse uses just one interval, so this gives an equivalence.

\subsection{A smooth potential}\label{a-smooth-potential}

\begin{namedproof}{Theorem}{moments}{Proof}

It suffices to prove the estimates on finite probability trees. For general martingales with finite right side approximate each \(S_i\) in \(L^{pr}\) by simple adapted variables and each \(\mathbb E_{i-1}b_i^p\) in \(L^r\) by simple predictable variables. Use increasing finite subfiltrations revealing all approximants at their specified times. Project \(S_n\) onto each time of those filtrations. Conditional contraction and the tower property give convergence of the projected martingales and of both terms in their costs in the indicated norms. The finite maximum passes to the limit.

Use the usual martingale renorming argument. Define

\[ N(x)^p=\sup_{(d_i)}
  \left(\mathbb E\|x+\textstyle\sum d_i\|^p-T^p\sum_i\mathbb E\|d_i\|^p\right).\]

This lies between \(\|x\|^p\) and \(T^p\|x\|^p\). For the upper bound prepend an independent random sign times \(x\) and multiply all later increments by that sign. Convexity, evenness and homogeneity give a norm. Starting with a random choice of \(\pm y\) and continuing with separate near optimizers gives \(N(x+y)^p+N(x-y)^p\le2N(x)^p+2T^p\|y\|^p\). Take a supporting functional \(L_x\) of \(N^p\) at \(x\). Then

\[ N(x+y)^p\le N(x)^p+L_x(y)+2T^p\|y\|^p,\qquad
 |L_x(y)|\le pN(x)^{p-1}T\|y\|.\]

\subsection{An estimate for one cost band}\label{an-estimate-for-one-cost-band}

Fix \(a>0\), \(m\ge1\), and \(R=B T a m^{1-1/p}\) for a large absolute \(B\). Start a new block whenever displacement in \(N\) from the block start reaches \(R\) or accumulated cost exceeds \(a^p\). A success reaches \(R\) with cost at most \(a^p\).

From any stopping time the conditional probability of reaching \(R/2\) with cost at most \(a^p\) is at most \(e^{-8m}\). Indeed until that crossing use \(Z_i=L_x(d_i)/(p(R/2)^{p-1}T)\) with \(x\) the displacement since that start. These are scalar martingale differences with \(|Z_i|\le b_i\). At a cheap crossing their sum is at least \(R/(8T)\) by telescoping the potential. For real \(u\), \(e^{u-|u|^p}\le1+u+3|u|^p\) by Taylor expansion on \([-1,1]\) and direct comparison outside. Thus the exponential of the partial sums of \(\lambda Z_i-3\lambda^p c_i\) is a nonnegative supermartingale starting at one. Take \(\lambda=m^{1/p}/a\) and stop at the crossing or horizon.

For a sharper count, first stop in each block on reaching \(R/4\) or exceeding the budget. A cheap first crossing ends at distance at most \(R/4+Ta\le R/2\). Hence conditionally it has probability at most \(e^{-8m}\) of continuing to success. The expected number of cheap first crossings is at most

\[ \frac{A_0}{a^2}\mathbb E\sum_i b_i^2\mathbf1_{\{b_i\le a\}}.       \tag{3}\]

Indeed use the scalar differences above with \(R/4\) in place of \(R/2\), truncate to \(b_i\le a\) and subtract their conditional means. On a cheap first crossing the removed terms vanish and the sum of absolute centering corrections is at most \(a^{1-p}\sum\mathbb E_{i-1}b_i^p\le a\). The centered sum therefore has magnitude at least \(a\) for \(B\) large. Take its expected square separately on each stopped first phase, including the last step even when it exceeds budget. Orthogonality bounds the sum of these expectations by the numerator in (3), since the phases use disjoint predictable sets of steps.

In any disjoint family, intervals with cost at most \(a^p\) and displacement above \(8R\) number at most the successes. Indeed all their steps have \(N\)-length at most \(Ta\). With at most two cuts inside such an interval, each of its at most three fragments has displacement at most \(2R+Ta\), and \(3(2R+Ta)<8R\). With at least three cuts, the block between the first two is complete and cheap. Different intervals charge different blocks.

\subsection{Sum before removing the budget}\label{sum-before-removing-the-budget}

Work conditionally after any stopping time with a fixed total budget \(D>0\). For counting, retain steps through the first step bringing cost above \(D\), but omit that last step if its predictable part alone would exceed the remaining budget. This is a predictable stopping rule. The sum of retained predictable costs is at most \(D\), so \(\mathbb E\sum_{\rm retained} b_i^p\le D\). Every path with remaining cost at most \(D\) is unchanged. Expectations below refer to this stopped process in the conditional law.

Use bands \(a_k^p=D2^{-k}\), \(k\ge0\), assigning intervals of cost \(u\) to \(a_k^p/2<u\le a_k^p\). Put

\[ m_k=r+\min\{\log(k+2),\log(2/(2-p))\}.\]

For each band let \(Y_k\) be the maximum sum of powered displacements on disjoint intervals in it exceeding the distance threshold \(8R\) at \(a_k,m_k\). Apply the counting bound also at \(m_k+1,m_k+2,\ldots\), charging each distance to the next threshold above it. Since \((m_k+l+1)^{p-1}\le m_k+l+1\), this gives

\[ \mathbb E Y_k\le A_1 T^p e^{-6m_k} a_k^{p-2}
       \mathbb E\sum_i b_i^2\mathbf1_{\{b_i\le a_k\}}.\]

Up to the cutoff, use \(a_k^{p-2}b_i^2\le b_i^p\) on the indicated steps and sum \((k+2)^{-6}\). After the cutoff, for \(b>0\),

\[ \sum_{k:a_k\ge b} a_k^{p-2} b^2
 \le b^p/(1-2^{-(2-p)/p})\le A_2 b^p/(2-p).\]

The frozen exponential contains \(((2-p)/2)^6\), which absorbs this loss. At two use only the first argument. Consequently \(\mathbb E\sum Y_k\le A_3 T^p D e^{-6r}\).

On paths within budget, the other intervals have powered displacement at most \(A_4 T^p u(r^{p-1}+H_p(D/u))\). For \(s_i=u_i/D\) on a disjoint family of positive cost intervals we have \(\sum s_i\le1\). Sort them in decreasing order and put \(y_i=s_i H_p(1/s_i)\). These too decrease, by differentiation. With a final zero, decompose into constant lists to get

\[ G(y)\le K\sum_i (y_i-y_{i+1})i/H_p(i)
       \le K\sum_i y_i/H_p(i).\]

If \(s_i\ge i^{-2}\) use \(H_p(i^2)\le2H_p(i)\) to bound the summand by \(2s_i\). Otherwise monotonicity in \(s_i\) bounds it by \(2i^{-2}\). Thus \(G(y)\le A_5 K\). Use \(G\le\ell_1\) on the excess. Markov\textquotesingle s inequality gives

\[ \Pr\{F^p>A_6 T^p D(K+r^{p-1}),\ C\le D\}\le e^{-6r} .            \tag{4}\]

Here \(F,C\) refer to the remaining path from the given stopping time.

\subsection{Remove the budget}\label{remove-the-budget}

The functional \(F\) is subadditive under concatenation. Split intervals at the cut and use that \(G((|v_i|^p))^{1/p}\) is a norm, by positive dual weights and Minkowski. Stop when \(F\) first exceeds \(t\). On \(C\le D=t^p/[A_6 T^p(K+r^{p-1})]\) the overshoot is at most \(t\). Thus (4) implies

\[ \Pr(F>3t)\le\Pr(C>D)+e^{-6r}\Pr(F>t).\]

Integrate against \(pr\,t^{pr-1}\) and absorb \(3^{pr}e^{-6r}<1/2\). Also \(F^p\le n^{p-1}C\) deterministically. This proves (1).\end{namedproof}

\section{Sharp examples on the line}\label{sec:2}

For a walk of \(m\) independent fair signs, with absolute positive probability,

\[             V_2^2\ge c m(1+\log(1+\log m)).               \tag{5}\]

Here is a short proof of this classical lower bound. Pass to the largest power of two \(2^h\le m\). For large \(h\) put \(k=\lfloor\log h/(2\log 24)\rfloor\). Call a dyadic block \(I\) good if its absolute sum exceeds \(\sqrt{k|I|}/4\).

Fix a step and go up its dyadic ancestors. When the previously unseen sibling has length \(b\ge2k\), divide it into \(k\) pieces of lengths at least \(b/(2k)\). A sign sum \(Z\) of length \(a\) has second moment \(a\) and fourth moment at most \(3a^2\). By symmetry and the second moment inequality it exceeds \(\sqrt{a/2}\) in a prescribed direction with probability at least \(1/24\). Ask this of each piece in the direction of the known child sum. This makes the parent good with conditional probability at least \(24^{-k}\ge h^{-1/2}\).

There are at least \(h/2\) opportunities. Thus for large \(h\) the maximal good blocks cover at least half the dyadic walk in expectation. With absolute positive probability they cover at least a quarter. They are disjoint, so summing squares gives (5). For bounded \(h\) use individual steps.

Choose \(j\) attaining \(K\). Take \(m=\min\{j,\lfloor\exp(1/(2-p))\rfloor\}\) signs followed by zeros, using \(m=j\) at two. The observed cost is \(m\) and \(C=2m\). Each displacement \(z\) satisfies \(|z|^p\ge m^{p-2}|z|^2\ge e^{-1}|z|^2\). Average a maximizing list in (5) over permutations of its first \(m\) slots. By convexity, with absolute positive probability,

\[ F^p\gtrsim G(\mathbf1_m)(1+\log(1+\log m))\gtrsim mK .\]

Indeed \(G(\mathbf1_m)/m\ge G(\mathbf1_j)/j\) by the same averaging and \(1+\log(1+\log m)\gtrsim H_p(j)\) by the cutoff. Taking \(G=\ell_1\) shows that the dependence on \(p\) in (2) is necessary.

For the moment term in (1) take \(\min(n,\lfloor r\rfloor)\) signs and require them all to agree. The full interval then gives the claimed power since the probability costs only an absolute factor after taking the \(r\)th root. On the line \(T^p\le2\) uniformly. Integrate the derivative of \(|x|^p\), using that \(\operatorname{sign}(x)|x|^{p-1}\) is \((p-1)\)-Hölder with constant at most two, then take conditional expectations.

\section{The exact price of dropping conditional costs}\label{sec:3}

\begin{statementblock}{Theorem}{observed}{Observed jumps alone}

For arbitrary Banach martingales in the same setting, write \(U_i=\sum_{j\le i}b_j^p\) and \(U=U_n\). Then

\[ \|F^p\|_r\le A T^p\big(K+\min\{r^p,n^{p-1}\}\big)\|U\|_r.
                                                        \tag{6}\]

The dependence on \(G,p,r,n\) is sharp up to absolute factors already on the line. In particular dropping the conditional term leaves the price of selecting intervals unchanged. Only the high moment term needs to grow.

\end{statementblock}

\begin{namedproof}{Theorem}{observed}{Proof}

The obstacle is a large jump which is possible given the past but does not occur. Above the entire past budget, the jumps that actually occur are geometrically sparse. Reserve the random variable

\[ B=\sum_i \mathbb E_{i-1}
             [b_i\mathbf1_{\{b_i^p>U_{i-1}\}}].\]

Before conditional expectation, the corresponding sum is at most \(4U^{1/p}\) pathwise. At every selected step the running budget more than doubles, and \(p\le2\). Thus \(\|B\|_{pr}\le4pr\|U^{1/p}\|_{pr}\). Indeed pair with a nonnegative dual variable and bound its largest conditional expectation by Doob\textquotesingle s inequality at the conjugate exponent.

\subsection{Three sizes at a fixed budget}\label{three-sizes-at-a-fixed-budget}

After any stopping time fix \(D>0\). For adapted \(0\le X_i\le1\) on the remaining steps, outside conditional probability \(e^{-10r}\),

\[       \sum\mathbb E_{i-1} X_i\le2\sum X_i+20r .\]

This follows by exponentiating half the left side minus the observed sum, since \(e^{-x}\le1-x/2\) on the unit interval. Work on the event \(U\le D\), including the past in \(U\).

\begin{itemize}
\tightlist
\item
  For \(b_i^p\le D/r\) keep the step and subtract its conditional mean, using zero before centering on the other steps. Apply the preceding comparison to \(X_i=(r/D)b_i^p\mathbf1_{\{b_i^p\le D/r\}}\). The observed and conditional costs of these centered differences sum to at most \(200D\) by Jensen\textquotesingle s inequality. Therefore (4) at moment parameter \(2r\) bounds the remaining \(F\) for this martingale by \(C_0 T D^{1/p}(K+r^{p-1})^{1/p}\) except on additional conditional probability at most \(e^{-12r}\).
\item
  For \(D/r<b_i^p\le D\) at most \(r\) such steps occur. Apply the same comparison to \(X_i=b_i D^{-1/p}\) on these steps and zero elsewhere. Their sum of lengths plus the sum of conditional mean lengths is at most \(23rD^{1/p}\) outside another exceptional event of conditional probability at most \(e^{-10r}\).
\item
  For \(b_i^p>D\) no such step occurs. Their conditional mean lengths sum to at most \(B\), since every past budget is at most \(D\).
\end{itemize}

The three centered sequences add to the original differences. Use the triangle inequality for \(F\) and total length for the last two sequences. Stop when \(F\) first exceeds \(t\) and put \(D=t^p/[C_1 T^p(K+r^p)]\) for a sufficiently large absolute \(C_1\). The overshoot is at most \(t\) on \(U\le D\). On \(B\le t/2\) the remaining path has \(F\le t\) off the exceptional events. Thus

\[ \Pr(F>3t)\le \Pr(U>D)+\Pr(B>t/2)+3e^{-10r}\Pr(F>t).\]

Integrate as for (1) and use the bound on \(B\). Combining with \(F^p\le n^{p-1}U\) proves (6).

\subsection{Sharpness at every horizon}\label{sharpness-at-every-horizon}

The simple walk giving the \(K\) term for (1) has deterministic cost, with \(U\) half its original cost. For the other term, if \(r\ge n/2\) use \(n\) fair signs and the event they all agree. If \(r< n/2\), set \(s=\lfloor r\rfloor\) and take

\[ l=\min\{\lfloor n/s\rfloor,\lceil (2s)^{1/(p-1)}\rceil\}.\]

Run \(sl\) independent steps equal to \(+1\) with probability \(1-1/l\) and \(1-l\) otherwise, stopping at the first negative step and padding with zeros. We have \(U\le sl+l^p\). With probability at least \(e^{-2s}\) the final value is \(sl\). The ratio in (6) is therefore at least

\[        e^{-2}\frac{(sl)^p}{sl+l^p}
          \gtrsim\min\{n^{p-1},r^p\}.\]

Indeed either \(sl\ge n/2\) or \(l^{p-1}\ge 2s\). This proves the lower bound.\end{namedproof}

\section{From quadratic cost to weighted variation}\label{sec:4}

\begin{namedproof}{Theorem}{variation}{Proof}

Take \(p=2\) and fix any symmetric norm \(G\) as in Theorem \ref{thm:moments}. Put \(R=F/\sqrt K\). The following argument uses only the triangle inequality for paths, subadditivity at a cut, monotonicity under restriction and the bound

\[                 \mathbb E R^2\le C\mathbb E\|X\|^2 .\]

Indeed (1) at \(r=1\) gives this bound by orthogonality. It also holds after a stopping time, conditionally on the past, with the same \(K\) by zero padding. Conditional estimates follow by testing against events known at the start. Throughout this proof \(R\) on a subinterval uses the original \(n\) and \(K\).

\subsection{One jump can skip the stopping threshold}\label{one-jump-can-skip-the-stopping-threshold}

Write \(f=\|X\|\) and \(f_i=\mathbb E_i f\). Starting at any stopping time \(a\), we claim for \(h>0\) known at \(a\) that

\[        \mathbb P_a\{R(S|_{[a,n]})>h\}\le C f_a/h.        \tag{7}\]

We can take \(f_a\le h\). Let \(\tau\) be the first subsequent time with \(f_i>h\), or infinity. Conditional on time \(a\), exit costs probability at most \(f_a/h\). The expected length of the exit jump, counted as zero if absent, is at most \(2f_a\), since the new value costs at most \(f_\tau\) and the old one at most \(h\).

Keep \(z_i=(S_i-S_{i-1})\mathbf1_{\{a<i<\tau\}}\) and center it conditionally at time \(i-1\). The conditional means removed have total expected length at most \(2f_a\). Indeed their negatives are the conditional means of the omitted exit jump, since \(\{a<i\le\tau\}\) is predictable.

The centered martingale has expected squared step cost at most \(6h f_a\). To see this, expand

\[ \sum_i\|z_i\|^2=
 \|S_b\|^2-\|S_a\|^2-2\sum_i\operatorname{Re}\langle S_{i-1},z_i\rangle,
 \quad b=\min(n,\tau-1).\]

At exit \(\|S_b\|\le h\), while without exit \(\|S_b\|^2\le h f_n\). Thus the first term costs at most \(2h f_a\) in conditional expectation. The cross term costs at most \(4h f_a\) by the preceding conditional mean estimate. Centering can only decrease the expected squared cost. Apply the second moment bound to the centered martingale and use total length for the removed means. Outside the exit event their sum recovers the original increments, proving (7).

\subsection{How long can one excursion last?}\label{how-long-can-one-excursion-last}

We need the weak estimate simultaneously over all lengths. For a vector \(z\) let \(z^*\) list its absolute coordinates in decreasing order. Use

\[ G(z)=\max_{j\le n}\frac{\|(z_i^*)_{i\le j}\|_{q/2}}{B(j)} .\]

This is a symmetric norm normalized on singletons. Its \(K\) is bounded absolutely. Indeed with \(\theta=1-2/q\),

\[ \max_{1\le j\le m}j^{-\theta}H_2(j)\asymp B(m).             \tag{8}\]

Below \(\exp(1/\theta)\) the power costs at most \(e\). Above it use \(u=\theta\log j\) and \(e^{-u}(1+\log(1+u))\le2\). At zero take \(j=m\). For \(j\le i\), use \(H_2(i)/i\le H_2(j)/j\) in the definition of \(K\). Thus (7) controls the maximum of \(V_q/\sqrt{B(l)}\) over all prefixes of length \(l\) after any start.

Write \(\sigma=w^{-1/(s-1)}\) and use superscripts on conditional expectations to specify the measure. We can assume both measures are finite by restricting to initial events where \(\mathbb E_0\sigma\) is bounded and exhausting the space.

At a finite start \(a\), initially zero, choose a height \(h_a\) and a density \(\nu\) for measuring duration. Write \(\sigma_a=\mathbb E_a\sigma\). For \(s\le2\) take \(h_a=f_a\) and \(\nu=f\). For \(s>2\) use

\[ u=(1+s)/2,\quad F_a=\left(\mathbb E_a^\sigma[(f/\sigma)^u]\right)^{1/u},
 \quad h_a=\sigma_a F_a,\quad \nu=\sigma .\]

Then \(f_a\le h_a\). When \(h_a=0\) there is nothing to estimate. For a trial duration \(m\ge1\) let \(b_m\) be the first \(t>a\) with

\[ f_t>L h_a\quad\text{or}\quad
 V_q(S|_{[a,t]})>L h_a\sqrt{B(\min(m,t-a))}.\]

Set \(b_m=n+1\) if there is no such time. Choose the least integer \(m\) with \(\mathbb E_a^\nu(b_m-a)\le m\). This choice is known at \(a\) and exists by \(m=n+1\). Put \(b=b_m\), \(\ell=b-a\). By monotonicity,

\[                m-1\le\mathbb E_a^\nu\ell\le m.\]

Restart at \(b\) if \(b\le n\). The expected duration under \(\nu\) sets a limit on the variation we allow before restarting.

For a large absolute \(L\), the restart probability given \(a\) is at most one half. The maximal inequality handles \(f_t\). Through duration \(m^2\), (7) with the preceding norm applies since \(B(m^2)\le2B(m)\). For the remaining times use pieces from \(a+j\) to \(\min(a+2j,n)\) for \(j=2^i m^2\), \(i\ge0\), starting before \(n\). On \(\{b>a+j\}\) the conditional cost at the beginning satisfies

\[ \mathbb E_a[{\bf1}_{b>a+j} f_{a+j}]
 \le h_a\Pr_a^\nu(b>a+j)^{1/3}
 \le h_a(m/j)^{1/3}.\]

For \(\nu=f\) the first bound holds even with exponent one by conditioning. For \(\nu=\sigma\) use Hölder with \(u\ge3/2\). Apply (7) on this piece with threshold \(c L h_a\sqrt{B(m)}/(i+1)^2\) for small absolute \(c\). The sum of the exceptional probabilities is at most

\[ \frac{C}{L}\sum_{i\ge0}(i+1)^2
    (m/j)^{1/3}\sqrt{B(j)/B(m)}\le C/L,\]

since \(B(j)\le 2B(m)+\log(1+i)\). Allow half the original threshold on the initial prefix and sum the rest by subadditivity. This proves the assertion, including the first triggering step.

\subsection{Why the two time budgets differ}\label{why-the-two-time-budgets-differ}

Split the observation times into blocks \([a,b)\). In any partition, internal increments use at most the variation up to \(b-1\). At most two endpoints of increments joining different blocks belong to one block. Each endpoint costs at most \(Lh_a\) in norm. Consequently

\[ V_q(S)\le C\left(\sum_a h_a^r B(\min(m,\ell))^{r/2}\right)^{1/r}
                                                               \tag{9}\]

for \(1\le r\le q\), with \(m,\ell\) local to each start. Paying for endpoints separately is what preserves the power \(q\).

Put \(D=A^{1/(s-1)}\), \(D_w=A\) and \(D_\sigma=D\). From any start the conditional expected number of remaining starts under \(\mu=w,\sigma\) is at most \(8D_\mu\). Indeed for either density \(\mu\), the weight condition and Jensen give

\[             \mu_a\le D_\mu(\mathbb E_a\sqrt\mu)^2 .\]

For \(w\), use \((\mathbb E_a w^{-1/(s-1)})^{1-s}\le(\mathbb E_a\sqrt w)^2\). For \(\sigma\) interchange the weights and use \(s'\). In the conditional sum of the right sides we may insert twice the indicator that \(a\) is the last start since that event has conditional probability at least one half. These events are disjoint, so Doob\textquotesingle s quadratic inequality gives the count after division by the initial density average. Also \(\sum_a\ell\le n+1\).

\subsection{Near integrability one}\label{near-integrability-one}

When \(1<s\le2\), take \(r=s\) in (9). Write \(R_a=f_a/\sigma_a\) and \(H=\max_i\mathbb E_i^\sigma(f/\sigma)\). Conditioning at each start and using \(w_a\sigma_a^s\le A\sigma_a\) gives

\[ \mathbb E w V_q^s\le C A\,\mathbb E\sigma
                \sum_a R_a^s B(m)^{s/2}.\]

We bound the sum twice. Without \(B\) the count under \(\sigma\) and Doob give

\[ \mathbb E\sigma\sum_a R_a^s
 \le 8D\,\mathbb E\sigma H^s\le8D(s')^s\mathbb E wf^s .\]

Indeed integrate level sets from the first start above each level. For the second bound use duration under \(f\) to save one maximal factor. Since \(m\le1+\mathbb E_a^f\ell\),

\[ \begin{aligned}
 \mathbb E\sigma\sum_a m R_a^s
 &=\mathbb E f\sum_a m R_a^{s-1}
 \le2(n+1)\mathbb E f H^{s-1}\\
 &\le 2(n+1)(s')^{s-1}\mathbb E wf^s .
 \end{aligned}\]

Here \((s')^{s-1}\le e\). Thus the sum without \(B\) costs at most \(C x\) times the input moment. For \(t,v\ge1\) and any \(d>0\), \(B(t)^d\le C_d B(v)^d(1+t/v)\) by logarithmic growth. Apply this with \(v=n/x\) to finish the upper bound.

\subsection{Reducing the other exponents to two counts}\label{reducing-the-other-exponents-to-two-counts}

For \(2<s\le8\) take \(r=\min(q,s-1)\), \(p=s/r\) and \(p'=p/(p-1)\). Pair the sum in (9) with \(gw\) for \(g\ge0\), \(\|g\|_{L^{p'}(w)}=1\). With \(v=(1+p')/2\) put \(J_a=(\mathbb E_a^w g^v)^{1/v}\). Conditional Hölder and the same growth bound for \(B\) give the upper estimate

\[ C_s\mathbb E\sum_a F_a^r J_a \sigma_a^r w_a B(t_a)^{r/2},
 \quad t_a=\min(m,1+\mathbb E_a^w\ell).                     \tag{10}\]

In particular \(t_a\le1+\mathbb E_a^\mu\ell\) for both measures. All constants here are bounded uniformly since \(1<r\le s-1\), \(2<s\le8\) and \(1/8\le1/p,1/p'\le7/8\).

\subsection{A sparse estimate with two counts}\label{a-sparse-estimate-with-two-counts}

For \(s>2\), \(1<r\le s-1\) set \(p=s/r\) and use \(F_a,J_a\) as above. For any subcollection selected at its starts let \(P_\mu\) bound the conditional expected number selected from each selected start onwards under \(\mu\). We use the following form of the mixed sparse estimate, keeping the counts explicit.

\[ \mathbb E\sum_{\rm selected} F_a^r J_a \sigma_a^r w_a
 \lesssim_s A^{1/p}(P_\sigma^{1/p}+P_w^{1/p'})
                    \|f/\sigma\|_{L^s(\sigma)}^r .            \tag{11}\]

Here and below sums omit absent starts. We include the proof.

First work below a selected start restricted to any event \(E\) known there. For nonnegative adapted coefficients \(\alpha_i\) at successive selected starts and \(z>1\) we have

\[ \int_E(\sum_i\alpha_i)^z\,d\mu
 \lesssim_z\int_E\sum_i\alpha_i
       (\mathbb E_i^\mu\sum_{j\ge i}\alpha_j)^{z-1}\,d\mu.\]

Truncate the coefficients first and pass by monotone convergence. For \(z\le2\) telescope tail powers and use conditional concavity. For \(z>2\) telescope prefix powers, writing \(S_i=\sum_{j\le i}\alpha_j\). The left side is at most \(z\int_E\sum_i\alpha_i S_i^{z-1}\,d\mu\). Expand \(S_i^{z-1}\) into successive increases bounded by \((z-1)\alpha_j S_j^{z-2}\). Interchange sums and condition at \(j\). Hölder with measure \(\alpha_j\,d\mu\) and exponents \((z-1)/(z-2),z-1\) gives the claim after absorption.

Under the original probability the expected tail sum of \(\sigma_j^r w_j\) at \(i\) is at most \(C_s A^\beta w_i^{1-\beta}\) with \(\beta=r/(s-1)\le1\). Indeed \(\sigma_j^r w_j\le A^\beta w_j^{1-\beta}\), the chance of reaching \(j\) is at most \(2^{i-j}\), and conditional Hölder gives the summable factor \(2^{(i-j)\beta}\). Apply the preceding inequality first to \(\sigma_i^r\) under \(w\), then to \(\sigma_i^{r-1}w_i\) under \(\sigma\). This gives

\[ \begin{aligned}
 \int_E(\sum_i\sigma_i^r)^p w\,d\mathbb P
 &\lesssim_s A P_\sigma\,\sigma(E),\\
 \int_E(\sum_i\sigma_i^{r-1}w_i)^{p'}\sigma\,d\mathbb P
 &\lesssim_s A^{p'/p}P_w\,w(E).
 \end{aligned}\]

Indeed multiply \(\sigma_i^r w_i\) by \((A^\beta w_i^{-\beta})^{p-1}\) or \((A^\beta w_i^{1-\beta}/\sigma_i)^{p'-1}\) respectively. The products are at most \(A\sigma_i\) and \(A^{p'/p}w_i\) by \(w_i\sigma_i^{s-1}\le A\).

To see why the two tests suffice, mark the first selected start and then each first \(F_i\) strictly above twice its last marked value. Independently mark doublings of \(J_i\) in the same way. Write \(P,Q\) for the latest respective marks at \(i\). The sums of the integrals of \(F_P^s\) under \(\sigma\) and \(J_Q^{p'}\) under \(w\) over their marks are bounded by the corresponding input powers times \(C_s\). This follows from geometric growth and Doob, since \(u<s\) and \(v<p'\).

For \(P\ge Q\) group by \(Q\). Every such \(P\) is assigned to the latest second mark at \(P\), namely \(Q\). Bound \(J_i\) by \(2J_Q\) and \(F_i\) by \(2F_P\). Inside the integral replace \(\sigma_i^r w_i\) by \(\sigma_i^{r-1}w_i\sigma\) by conditioning at \(i\). Only now replace \(F_P^r\) by the supremum over all \(P\) assigned to \(Q\). Pair this supremum in \(L^p(\sigma)\) with the second test below \(Q\). Hölder over the marks gives the \(P_w^{1/p'}\) term in (11), since the sum of the \(p\)th powers of those suprema is bounded by the sum of \(F_P^s\) over the first marks. For \(Q>P\) group by \(P\). Replace \(\sigma_i^r w_i\) by \(\sigma_i^r w\) and use the first test with the supremum of \(J_Q\) assigned to \(P\), now in \(L^{p'}(w)\). This gives the \(P_\sigma^{1/p}\) term.

For \(2<s\le8\) apply (11) to starts with \(2^j\le B(t_a)<2^{j+1}\), \(j\ge0\). If \(b_j\) is the least \(t\ge1\) with \(B(t)\ge2^j\), then \(P_\mu\lesssim_s\min(D_\mu,n/b_j)\) by summing expected lengths. Ignore empty levels. For \(z=\min(n,D_\mu)\) and \(\gamma=1/p\) or \(1/p'\),

\[ \sum_j 2^{jr/2}\min(z,n/b_j)^\gamma
       \lesssim_s z^\gamma B(n/z)^{r/2}.\]

Sum a geometric series up to \(2^j\le B(n/z)\). Beyond it use \(2^{jr/2}\le C_s B(n/z)^{r/2}(b_j z/n)^{\gamma/2}\) and the at least geometric growth of \(b_j\). All constants are uniform for \(2<s\le8\) since \(\beta,1/p,1/p'\) are bounded away from zero, \(s/u,p'/v\) away from one, and \(p,p'\) are bounded. Take \(r\)th roots. If \(r=s-1<q\), the second term with \(r\) in place of \(q\) is absorbed by the first since \(y^{1/(s-1)}\lesssim x\) and \(y\ge x\).

\subsection{Large moments}\label{large-moments}

For \(s\ge8\) we need (11) only for \(s/2\le r\le s-1\), without any duration factor. In this range it gives, with an absolute constant,

\[ \left\|\left(\sum_a h_a^r\right)^{1/r}\right\|_{L^s(w)}
 \le C A^{1/s}\left[x^{1/s}+\min(n,A)^{1/r-1/s}\right]\|f\|_{L^s(w)}.
                                                               \tag{12}\]

Indeed pair the sum with \(gw\) as in (10), omitting \(B\). Here \(p\le2\), \(2\le p'\le s\) and \(\beta\ge1/2\). The geometric tail estimate has absolute constant. The inequality for tail sums of coefficients has constant at most \((Cz)^{2z}\) by the displayed Hölder argument. After the test roots this costs at most \(C(p')^2\) before the final \(r\)th root. The maximal functions of \(F_i\) and \(J_i\) cost an absolute factor in their respective norms since \(s/u,p'/v\ge4/3\). The doubling comparisons cost at most \(2^{r+1}\), which completes the check of constants.

For \(q\ge s/2\) use \(r=\min(q,s-1)\). Now \(B\) is bounded, and \(y^{1/(s-1)}\le Cx\), so (9) and (12) suffice. For smaller \(q\) put \(p_0=s/q\) and group consecutive starts in chunks of \(M=\min(n+1,\lceil 64sA\rceil)\), allowing a shorter last chunk. For one chunk \(I\) define \(U_I=\sum_{a\in I} h_a^q B(\ell)^{q/2}\). By Hölder,

\[ U_I^{1/q}\le C M^{1/q-2/s}\sqrt{B(n/y)}
                  \left(\sum_{a\in I}h_a^{s/2}\right)^{2/s}.\]

Indeed \(B\) is bounded for \(q\ge3\). Otherwise \(1/q-2/s\ge1/12\), so the growth estimate for \(B\) and \(\sum\ell\le n+1\) suffice.

Why can we use just one chunk length even on very long paths? From any start, Markov\textquotesingle s inequality gives probability at most \(1/2\) under \(w\) of seeing more than \(\lceil16A\rceil\) further starts. Iterate at successive starts. At the end of a complete chunk the conditional chance of \(j\ge1\) more chunks, counting a partial one, is at most one for \(j=1\) and at most \(2^{-(j-1)2s}\) thereafter if \(M<n+1\). For \(M=n+1\) there is only one chunk. Writing \(N\) for the number of chunks, Hölder gives

\[ (\sum_{i=1}^N U_i)^{p_0}
 \le 2^{p_0}\sum_{i=1}^N 2^{p_0(N-i)} U_i^{p_0}.\]

Each \(U_i\) is known at the end of its chunk, when all its lengths are known. The preceding tail bounds the conditional mean of \(2^{p_0(N-i)}\) by \(C^{p_0}\). Thus after integration we may sum the individual \(p_0\)th moments at cost \(C^{p_0}\). Use \(\sum_I(\sum_{a\in I}h_a^{s/2})^2\le(\sum_a h_a^{s/2})^2\) and (12) at \(r=s/2\). Since \(M\asymp y\) and \(x\lesssim y\), the result is bounded by the second term of the theorem.

\subsection{Two ways to spend the horizon}\label{two-ways-to-spend-the-horizon}

For every \(m\ge1\) there is a real martingale block starting at zero, bounded by \(1/4\), with variation at least \(c\sqrt{B(m)}\) with absolute positive probability. Use \(j\) signs attaining (8), scaled by \(c_0/\sqrt j\), and pad to \(m\) steps. Indeed \(V_q^2\ge j^{-\theta}V_2^2\), so (5) applies. Stop on first reaching absolute value \(1/8\). By Doob, choosing \(c_0\) small keeps the probability of stopping below half the success probability.

For \(n=1\) take an indicator of a fair outcome and weights \(1,A\) with the smaller weight there. Now take \(n\ge2\). For a budget \(z=x\) or \(y\) use \(N=\max(1,\lfloor z/2\rfloor)\) cycles of \(m=\lfloor n/N\rfloor-1\) steps plus a fair coin each. Thus \(N\asymp z\), \(m\asymp n/z\). Use independent blocks and coins and pad unused time.

For \(z=x\) and \(D\ge4\) start a positive martingale \(Z\) at one. From a live value \(a\) run \(a(1+Z^*)\) with \(Z^*\) the block above. Multiply its endpoint by \(\delta=2/D\) and freeze, or by \(2-\delta\) and continue, according to the coin. Put \(w=Z_n^{1-s}\). At every live time \(i\), \(Z_n\ge\delta Z_i/2\). Indeed each continuation increases the starting value by at least \(9/8\), and block values lie between \(3/4\) and \(5/4\) of their start. Thus \(\sigma_i=Z_i\) and \([w]_{A_s}\le A\). With \(\lambda=1-\delta/2\), the expected live value after \(i\) coins is \(\lambda^i\).

For \(s\le2\) pay \(X=Z_n\) only on survival through all \(N\) coins. The input moment is \(\lambda^N\). During block \(i+1\) the martingale of this payoff equals \(\lambda^{N-i}Z\) because each remaining coin retains the fraction \(\lambda\) in expectation. A successful block followed by exit has weight at least \((5\delta a/4)^{1-s}\). Summing over these disjoint events gives

\[ \frac{\mathbb E w V_q^s}{\mathbb E w |X|^s}
 \ge c^s A B(m)^{s/2}\sum_{i=0}^{N-1}\lambda^{(s-1)(N-i)}
 \gtrsim c^s A B(m)^{s/2} N .\]

Indeed \((s-1)N\delta\) is bounded. For \(s>2\) pay \(X=Z_n\) on all paths. The input moment is one. The same calculation gives the sum \(\sum_{i<N}\lambda^i\gtrsim N\) since now \(N\delta\) is bounded.

When \(D<4\) and \(s>2\), \(A^{1/s}\) and \(x\) are bounded, so use one unweighted block of length \(n\). For \(D<4\) and \(s\le2\), use the cycles with \(\delta=0\), \(w=1\) and \(X=Z_n\). Then \(A\le4\), \(\mathbb E Z_n=1\) and \(Z_n\le(5/2)^N\), giving bounded input moment since \((s-1)N\) is bounded. Before each coin the expected live starting value is one, hence its \(s\)th moment is at least one. Successful blocks followed by exit again give the first term.

For \(z=y\) start each live block at zero. On exit double the endpoint and freeze. On continuation reset to zero. Let \(w\) be the likelihood ratio changing only the exit probability to \(\delta=1/(2A)\). Every descendant of a live node has final weight at least \(2\delta\) times its current conditional weight. Thus \([w]_{A_s}\le A\) and \(\mathbb E w|X|^s\le N\delta\). Survival has weighted probability \((1-\delta)^N\ge e^{-Cs}\) and leaves the blocks independent. Conditionally, a fixed fraction succeed with absolute positive probability. Concatenating partitions gives variation at least \(cN^{1/q}\sqrt{B(m)}\) there. Division by the input norm yields the second term. Taking the supremum over horizons uses only that \(s^{1/s}\) and \((s')^{1/s'}\) are absolutely bounded.\end{namedproof}

\section{What replaces square variation at the endpoint?}\label{sec:5}

At \(q=2\) the horizon cannot disappear unless we discount small increments. \href{https://arxiv.org/pdf/1908.05937\#page=2}{Zorin-Kranich, Remark 1.4} suggests the double logarithm from Taylor\textquotesingle s Brownian motion result. We can use precisely this discount, even with weights.

\begin{statementblock}{Corollary}{endpoint}{The double logarithm}

For \(0<t\le1\) put

\[ \Phi(t)=\frac{t^2}{1+\log(1+\log(1/t^2))}.\]

Set \(\Phi(0)=0\) and \(\Phi(t)=2t^2-1\) above one. For each partition take the infimum of \(\lambda>0\) for which \(\sum_i\Phi(\|\Delta S_i\|/\lambda)\le1\), where \(\Delta S_i\) are the successive partition increments. Let \(V_\Phi\) be the supremum of these infima. For \(1<s<\infty\) and \(A\ge1\) keep \(x,y\) as before and write \(H(t)=1+\log(1+\log t)\). Then with absolute constants,

\[ \sup_{[w]_{A_s}\le A,\,X\ne0}
 \frac{\|V_\Phi(S)\|_{L^s(w)}}{\|X\|_{L^s(w)}}
 \asymp A^{1/s}\left(x^{1/s}
       +y^{1/2-1/s}\sqrt{\frac{H(n/y)}{H(n)}}\right).\]

The supremum over all horizons has order \(s'A^{1/(s-1)}+\sqrt{sA}\).

\prooflink{endpoint}{Proof}\end{statementblock}

Replacing \(\Phi\) by a Young function \(\Lambda\) with \(\Lambda(t)/\Phi(t)\to\infty\) as \(t\downarrow0\) destroys even the uniform unweighted bound. If \(\Lambda(\sqrt u)\) is convex, the unweighted bound requires \(\Lambda(t)=O(\Phi(t))\) near zero.

\begin{namedproof}{Corollary}{endpoint}{Proof}

Let \(G\) be the Luxemburg norm for \(\Psi(u)=\Phi(\sqrt u)\). This function is increasing and convex. On \((0,1)\) its derivative is \(1/H_2(1/u)+1/[(1+\log(1/u))H_2(1/u)^2]\), increasing to two. Thus the functional \(F\) in Theorem \ref{thm:moments} at \(p=2\) is \(V_\Phi\). We have

\[ G(\mathbf1_j)=1/\Psi^{-1}(1/j)\asymp j/H_2(j)\]

by substitution, since \(H_2(j/H_2(j))\asymp H_2(j)\). Hence \(K\) is absolutely bounded.

Use (7) to restart when \(f_t\) or the variation since the last start exceeds \(L f_a\). As before the conditional probability of restarting is at most one half. On lists from disjoint blocks, the squared norm is at most the sum of the squared block norms by the triangle inequality for \(G\). Crossing increments cost at most twice the sum of the squares of their endpoint norms since \(G\le\ell_1\). Thus

\[ V_\Phi(S)\lesssim\left(\sum_a f_a^2\right)^{1/2}.\]

This is (9) without the duration factor, at exponent two. For \(s\le2\) sum \(s\)th powers, using the preceding count under \(\sigma\) and Doob, or the trivial bound of \(n+1\) terms by conditional Hölder. This gives \(C(Ax)^{1/s}\) times the input norm. For \(2<s\le3\) use (11) with \(r=s-1\) and no duration factor. Here \(y^{1/(s-1)}\lesssim x\), giving the same conclusion.

\subsection{How many increments are large?}\label{how-many-increments-are-large}

Suppose \(s>3\). Take a maximizing partition and put \(J=\lceil\sqrt y\rceil\). Separate its \(J\) largest increments in norm, or all if fewer, breaking all ties by fixed orders on the finite lists. On the rest each squared increment is at most \(V_2^2/J\). Thus the remaining list has \(\Phi\)-norm at most \(C V_2/\sqrt{H(y)}\). Indeed at that normalization the squared arguments are bounded by \(H(y)/(C^2 J)\), so their denominators are at least \(cH(y)\). If \(n\le y^2\) this suffices for the remainder since \(H(y)\asymp H(n)\) and the variation theorem at two applies. If \(n>y^2\), \(H(n/y)\asymp H(n)\) and we can instead estimate the whole list by the argument for large increments below, allowing all starts.

For the \(J\) selected increments the earlier block argument gives the square root of a sum of \(C f_a^2\) over a path-dependent set of at most \(2J\) starts. Indeed each selected interval either belongs to one block or uses the two blocks of its endpoints. For \(s\ge8\) use \(f_a\le h_a\), Hölder and (12) with \(r=s/2\). This gives after dividing by the input norm

\[ C A^{1/s} y^{1/s}(2J)^{1/2-2/s}.\]

The saving compared with \(A^{1/s} y^{1/2-1/s}\) is at least a constant times \(y^{1/8}\), enough for \(\sqrt{H(n)}\) if \(n\le y^2\). When allowing all starts use the chunk argument at two without any \(B\) factor instead.

For \(3<s<8\) take \(r=2\) in (11). Pair the sum of selected squares with \(gw\) as in (10). The selection need not be known at a start. Conditional Hölder with exponent \(6/5<p'\) bounds the new coefficient by

\[                c_a=\Pr_a^w(a\text{ selected})^{1/6},\]

using \(J_a=(\mathbb E_a^w g^{6/5})^{5/6}\) in (11). This change keeps the maximal inequality uniform since \(p'\ge4/3\). Group starts by \(2^{-j-1}<c_a\le2^{-j}\) for \(j\ge0\). The conditional counts on this group satisfy

\[ P_\sigma\lesssim x,\quad P_w\lesssim\min(y,2^{6j}J).\]

The second estimate follows by summing conditional selection probabilities and conditioning back at the initial start. Put \(\gamma=1-2/s\ge1/3\). Summing (11) with factors \(2^{-j}\) leaves the \(x\) term unchanged up to constants, while

\[ \sum_{j\ge0}2^{-j}\min(y,2^{6j}J)^\gamma
       \lesssim y^\gamma y^{-1/24}.\]

Indeed split at \((\log_2 y)/24\). This absorbs \(H(n)\) for \(n\le y^2\). For all starts just use (11) once with \(P_w\lesssim y\).

\subsection{Why both terms occur}\label{why-both-terms-occur}

The first cycle construction needs only one increment in each successful block. Use a single scaled sign and pad that block with zeros. The same exit calculation therefore gives the \(x\) term. For the \(y\) term take the reset construction with the block estimate at \(q=2\). On survival with many successes, \(V_2^2\gtrsim y H(n/y)\). Averaging the squared increments over permutations of all \(n\) slots gives

\[ V_\Phi^2\ge V_2^2 G(\mathbf1_n)/n\gtrsim y H(n/y)/H(n).\]

Use the same weighted survival probability and input norm as before. At \(n=1\) use the single indicator. Letting \(n\) increase with \(s,A\) fixed gives the uniform statement.

For the last assertions take \(j\) signs and normalize the walk by \(\sqrt j\). Its terminal \(L^s\) norm is bounded by the subgaussian tail. With fixed positive probability some partition has squared sum at least \(cH_2(j)\) while the path stays in a fixed bounded interval, by (5) and Doob. At any fixed normalization \(\lambda>0\) the sum of \(\Phi\) on this partition is bounded below uniformly for large \(j\). Indeed increments below \(1/\sqrt j\) contribute at most one to the squared sum, and the remaining denominators are at most \(C_\lambda H_2(j)\). If the sum of \(\Lambda\) were at most one, only boundedly many normalized increments could exceed any fixed small threshold where \(\Lambda\) is positive. Their squared sum is bounded too. On the rest the ratio can be made arbitrarily large, a contradiction. Thus every fixed \(\lambda\) eventually fails on an event of fixed positive probability.

If \(\Lambda(\sqrt u)\) is convex, a uniform bound gives on some such paths a fixed admissible \(\lambda\) by Markov\textquotesingle s inequality. Jensen with zero padding gives \(j\Lambda(c'\sqrt{H_2(j)/j})\le1\). Monotonicity between consecutive values proves the claimed necessity.\end{namedproof}

\section*{Contributions and review}
The author directed the research. OpenAI coding agents developed
the arguments, compared prior work and wrote the manuscript.
Separate AI readers examined the proofs. Independent human
mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}